\documentclass[11pt]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\title{A Quantitative Beurling--Helson Theorem at Every Power}
\author{John Tripodo}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a nonaffine continuous circle map we prove a lower bound at every individual Fourier power, without assumptions on neighboring powers:
\[
  \|e^{in\varphi}\|_{A(\T)}\ \ge\
  c\left(\frac{\log (|n|d)}{[\log\log(3+|n|d)]^2}\right)^{1/8}
\]
where \(d=D(\varphi)>0\) is the phase defect, \(c>0\) is absolute, and \(|n|d\) is sufficiently large. In particular Sanders's 2026 rigidity theorem holds with its small-norm hypothesis imposed along just one unbounded sequence of powers, rather than all sufficiently large powers. More generally, if a finite complex measure on the real line has total variation at most \(M\ge1\) and unimodular Fourier transform, the affine-invariant translation defect \(D\) of its continuous argument satisfies
\(\log(2+D)\le C M^8\log^2(2M)\).
Four ingredients are decisive: a reversed pair comparison removes an absolute covariance loss; a single diagonal covariance bound survives mixtures and products; a clipped variance-log selector controls primitive history; and entropy priced by simultaneous mean-energy gains finds the required hit witnesses. Grouped alternating phase corrections and an elementary continuous covering lemma then close the argument. This answers quantitatively a question of Lebedev about bounded norms along an unbounded subsequence, including phases that are not absolutely continuous. The result transfers robustly to near-unimodular transforms at tolerance \(\exp(-CM^2\log(2M))\) and to compact connected abelian groups. The sharp ordinary-logarithmic individual-power bound remains open.
\end{abstract}

\section{Statement and context}
Write \(A(\T)\) for the Wiener algebra on \(\T=\R/(2\pi\mathbb Z)\), with \(\|f\|_A=\sum_{k\in\mathbb Z}|\widehat f(k)|\). The circle is identified with the complex unit circle when discussing powers. The classical Beurling--Helson theorem \cite{BH} says that a continuous circle map whose Fourier powers have uniformly bounded Wiener norms is affine. Lebedev \cite{Leb12}, Konyagin--Shkredov \cite{KS}, and Sanders \cite{Sanders} obtained quantitative rigidity under growth envelopes on the powers. In particular Sanders's April 2026 version gives an all-large-powers envelope with exponent \(1/8-\varepsilon\); the Oxford repository records the corresponding journal article as accepted on 8 December 2026. Corollary~\ref{circle} implies Sanders's Theorem~1.4, even if, for any fixed \(\varepsilon>0\), the growth envelope \(O((\log|n|)^{1/8-\varepsilon})\) is assumed only along an unbounded sequence of integer powers: the ratio of our lower rate to that envelope grows without bound for every nonaffine phase. Taylor \cite[p.~183]{Taylor} recalls the real-line invertible-measure factorization \(\mu=\eta^k*\delta_x*\exp(\omega)\); choosing \(\widehat\eta(t)=(t-i)/(t+i)\) shows qualitatively that \(D(p)<\infty\) for each unitary measure. For torsion-free discrete groups, Corwin \cite[Theorem~4]{Corwin}, using Arens--Royden, shows that every unitary measure is a point mass convolved with an exponential, giving the same qualitative finiteness for atomic unitary measures on \(\R\). Corwin's proof also uses the finite-torus reduction underlying the qualitative part of Corollary~\ref{compact}. Neither result bounds the defect in terms of the norm alone; Theorem~\ref{main} supplies such a uniform quantitative bound.

In Remark~5 and equation~(21) of \cite{Leb12}, Lebedev asks whether a nonlinear continuous map can have bounded Wiener norms on an unbounded sequence of integer powers, and proves that this is impossible for absolutely continuous maps. An unrefereed recent preprint of Ohrysko \cite{Ohrysko} claims the logarithmic rigidity threshold in Kahane's original all-powers formulation via a translated-block average. Its Section~8.2 explicitly distinguishes long averages from each individual power and leaves the latter problem unresolved. Thus the assertion below strengthens a different aspect of the conclusion: the exponent is not optimal, but it applies to every power. Neither the ordinary-logarithmic pointwise estimate nor exhaustive priority clearance is claimed here.

For a continuous argument \(p:\R\to\R\), define
\[
 \rho_p(t)=\osc_x(p(x+t)-p(x)),\qquad D(p)=\sup_t\rho_p(t).
\]
This defect is unchanged upon adding an affine function.

\begin{theorem}\label{main}
Let \(\mu\) be a finite complex measure on \(\R\), with \(\|\mu\|\le M\), \(M\ge1\), and \(\widehat\mu\) exactly unimodular. Every continuous argument \(p\) of \(\widehat\mu\) satisfies
\[
 \boxed{\log(2+D(p))\le C M^8\log^2(2M).}
\]
The constants are absolute.
\end{theorem}

\begin{corollary}\label{circle}
For every continuous nonaffine circle-map lift \(\varphi\), let \(d=D(\varphi)>0\). Then for every integer \(n\) with \(|n|d\) sufficiently large,
\[
 \|e^{in\varphi}\|_{A(\T)}\ge c\left[\frac{\log(|n|d)}{[\log\log(3+|n|d)]^2}\right]^{1/8}.
\]
An infinite norm satisfies the inequality automatically.
\end{corollary}
\begin{proof}
When the norm is finite, the Fourier coefficients of \(e^{in\varphi}\) form a discrete measure on \(\R\) with exactly that total variation. Its continuous argument \(n\varphi\) has defect \(|n|D(\varphi)\). Here \(D(\varphi)<\infty\), since for the integer degree \(m\), \(\varphi(x)-mx\) is continuous and \(2\pi\)-periodic. If \(D(\varphi)=0\), the increments of \(\varphi\) are independent of the initial point, and the continuous Cauchy equation gives affinity. Apply Theorem~\ref{main}; if the norm is less than \(\log(3+|n|d)\), bound its logarithm by a constant times \(\log\log(3+|n|d)\) and invert. Otherwise the result is immediate.
\end{proof}

We prove the exact theorem first, using only elementary measure and probability estimates plus a finite topological argument. The analytic difficulty is that fractional powers of low-amplitude translation means may have zero transforms; one cannot globally lift their arguments. Instead, local tests certify entire nonzero homotopy squares. The combinatorial difficulty is to bound the number of corrections without summing exponentially many independent terms. The following proof resolves both. The proof develops these variance and entropy estimates before using any topological counting.

\section{Translation means and binary entropy selection}

Use \(\widehat\mu(x)=\int e^{ix\xi}\,d\mu(\xi)\), and write \(\mu=\vartheta|\mu|\). A \emph{multiplier} is a measurable function \(g\) with \(|g|\le1\); put \(f_g=\widehat{g\mu}\), \(e_t(\xi)=e^{it\xi}\). Then \(|f_g|\le M\), \(|f_g-f_{g'}|\le\|g-g'\|_{L^1(|\mu|)}\), and \(f_{ge_t}(x)=f_g(x+t)\).

An \emph{exact translation mean} is \(w(\xi)=\EE_t e_t(\xi)\), for a finitely supported real random variable \(t\). Write \(\nu=|\mu|\) throughout. Its strong variance is at most \(\kappa^2\) if
\begin{equation}\label{weak}
 \EE_t\left|\int \psi(e_t-w)\,d\mu\right|^2\le\kappa^2
 \quad\text{for every bounded measurable }\psi\text{ with }\int |\psi|^2d\nu\le M.
\end{equation}
For arbitrary bounded \(\psi\), homogeneity gives the bound \(\kappa^2\|\psi\|_2^2/M\); the usual multiplier weak variance follows. Means are continuous, equal to one at zero, and bounded by one. A mask below is a real nonnegative mean. We will strengthen and compose the variance bound below. For an exact mean \(U\), unimodularity gives
\begin{equation}\label{rawgood}
 1-|f_U(x)|^2=\operatorname{Var}_t(f(x+t))\le\kappa_U^2.
\end{equation}
We call a transform \emph{good} if its squared modulus differs from one by at most \(1/10\). Every good transform is uniformly continuous and nonzero. Its continuous arguments on \(\R\) are uniformly continuous: uniform continuity confines sufficiently short image segments to a disk separated from zero, in which the argument increment is the small principal one. Thus each \(\rho_p\) is finite, continuous, even and subadditive.

\begin{lemma}[Polar covariance]\label{polar}
A mean satisfying \eqref{weak} obeys
\[
 \iint |w(\xi-\zeta)-w(\xi)\overline{w(\zeta)}|\,d|\mu|(\xi)d|\mu|(\zeta)
 \le M\kappa.
\]
\end{lemma}
\begin{proof}
The residual is
\(\EE_t[(e_t(\xi)-w(\xi))\overline{e_t(\zeta)}]\).
Fix \(\zeta\) and choose the test in \(\xi\) to be its polar sign, absorbing \(\overline\vartheta\). Interchange the finite expectation and the integral. The resulting absolute value is at most
\(\EE_t|\int \psi(e_t-w)d\mu|\le\kappa\)
by \eqref{weak} and Cauchy--Schwarz. Integrating in \(\zeta\) gives the result.
\end{proof}

\begin{lemma}[Binary tail price]\label{tails}
A centered finite real random variable \(X\) of variance \(V>0\) has a signed tail \(A=\{\pm X\ge t\}\), \(t>0\), with probability \(r\in(0,1)\) and integer \(k\ge0\) such that \(2^kr\ge1\) and \(t^2\ge V(k+2)/8\). Its binary entropy is at most \(r(k+2)\).
\end{lemma}
\begin{proof}
Test thresholds with squared values \(V(k+2)/8\); if all fail, both signed tail probabilities at threshold \(k\) are less than \(2^{-k}\). The variance, by the layer-count inequality, is at most \((V/8)(2+2\sum_{k\ge0}2^{-k})=6V/8\), a contradiction. The layer-count inequality for increasing \(a_k\to\infty\) is \(y\le a_0+\sum_k(a_{k+1}-a_k)\ind_{\{y\ge a_k\}}\), by telescoping up to the last threshold below \(y\). A nonempty positive signed tail has probability less than one by centering. Finally \(-r\log r-(1-r)\log(1-r)\le r(k+2)\) since \(\log(1/r)\le k\log2\le k\) and \(-(1-r)\log(1-r)\le r\).
\end{proof}

We will use an elementary one-child principle. If a finite partition with child probabilities \(r_j>0\) has average code length \(\sum_j r_j\log(1/r_j)\) at most the probability-weighted increase of some potential, at least one child satisfies this inequality individually. Choosing that child telescopes its log probability cost along a proper finite-subset descent. This is the usual entropy accounting without needing a bound on tree depth.

For a nonempty finite indexed family \((a_j)_{j\in I}\) of measurable functions in the closed unit disk, use the uniform average \(\EE_j\), and put \(m=\EE_j a_j\) and \(V=\EE_j|a_j-m|^2\). Given \(\lambda,\varepsilon>0\), the standardized covariance condition is
\begin{equation}\label{standardized}
 \EE_j\left|\int \psi(a_j-m)d\nu\right|^2
 \le\frac{\lambda}{M}\int |\psi|^2(V+\varepsilon)d\nu
 \quad\text{for every bounded measurable }\psi .
\end{equation}
Absorb the polar factor \(\vartheta\) when using \(d\mu\); this does not change squared norms. This condition is equivalent to strong variance at most \(\lambda\) of the normalized functions \((a_j-m)/\sqrt{V+\varepsilon}\). In particular it gives ordinary strong variance at most \((1+\varepsilon)\lambda\). We use covariance-operator shorthand \(C_a\preceq(\lambda/M)\operatorname{diag}(V+\varepsilon)\) for this quadratic form inequality, never for an entrywise comparison.

\begin{lemma}[Standardized entropy selection]\label{mix}
There is a subfamily indexed by \(I'\subseteq I\) of relative size \(|I'|/|I|\) at least
\[
 u(\lambda,\varepsilon)=\exp[-C(M^2/\lambda)\log((1+\varepsilon)/\varepsilon)]
\]
meeting \eqref{standardized}, with its own mean and variance.
\end{lemma}
\begin{proof}
At each node put \(\mathcal L=-\int\log(V+\varepsilon)d\nu\). If \eqref{standardized} fails, a real or imaginary scalar component \(X\) of a normalized test with squared norm at most \(M\) has variance \(V_X>\lambda/2\). Use Lemma~\ref{tails}. The chosen child's deviation \(m'-m\) satisfies \(\int|m'-m|^2/(V+\varepsilon)d\nu\ge t^2/M\) by Cauchy--Schwarz. For the full binary split the pointwise total-variance identity is \(V-\EE V_{\rm child}=\EE|m_{\rm child}-m|^2\). Concavity of log gives
\[
 \EE\mathcal L_{\rm child}-\mathcal L
 \ge\int\frac{\EE|m_{\rm child}-m|^2}{V+\varepsilon}d\nu
 \ge rt^2/M.
\]
Hence the split entropy is at most \(16M/\lambda\) times the expected increase of \(\mathcal L\). Use the one-child principle to telescope the cost. All splits are proper and a singleton passes. The potential has range length at most \(M\log((1+\varepsilon)/\varepsilon)\), proving the assertion. The expected increase is nonnegative for \emph{every} partition, and the same charge telescopes over full refinement trees. This is a standardized version of entropy-priced weak regularity (cf.~\cite{FK}).
\end{proof}

We use finite tests on frequency pairs. Let \(D=\xi-\zeta\), and write \(d|\mu|^2\) and \(d\mu\,d\bar\mu\) for the corresponding product measures. The exact convolution identity
\begin{equation}\label{atom}
 \mu*\widetilde\mu=\delta_0,\qquad \widetilde\mu(E)=\overline{\mu(-E)}
\end{equation}
follows from Fourier uniqueness. Therefore every bounded continuous \(W\) with \(W(0)=1\) satisfies
\[
 \iint e^{ixD}W(D)\,d\mu(\xi)d\bar\mu(\zeta)=1.
\]
The comparison function needs no Fourier norm bound.

\begin{lemma}[Absolute mass drop]\label{massdrop}
Let \(g=\widehat\sigma\) for a finite complex measure \(\sigma\), with \(\|g\|_\infty\le2\). If \(|g(x+t)-g(x)|>1\) anywhere, then \(\int(1-\cos(t\xi))d|\sigma|>1/14\).
\end{lemma}
\begin{proof}
For \(|z|=1\) the exact polynomial identity
\[
 (z-1)-(z^8-1)/8=-(z-1)^2(7+6z+5z^2+4z^3+3z^4+2z^5+z^6)/8
\]
bounds the left side by \(7(1-\Re z)\). Insert \(z=e^{it\xi}\) and integrate. The term \(|g(x+8t)-g(x)|/8\) is at most \(1/2\), so the asserted bound follows.
\end{proof}
For good \(g\), a translation with argument-increment oscillation \(>2\pi\) yields antipodal phases at some point by continuity, a chord \(>1\). Thus for any family of at least 20 pairwise such-separated points its character mean \(m\) satisfies \(\int(1-|m|^2)d|\sigma|>19/(20\cdot14)>1/20\), by averaging the bound over distinct ordered pairs.

\section{Diagonal covariance invariants}
Throughout this section assume \(0<\varepsilon\le1\) (as ensured by the later choice \eqref{params}). The masks are real nonnegative exact means. For any complex exact mean \(m\) write \(C_m(\xi,\zeta)=m(D)-m(\xi)\overline{m(\zeta)}\). These are positive covariance kernels. A primitive mask \(w=|m|^2\) is generated at append from a character mean \(m\) satisfying \eqref{standardized}. Its exact difference-translation witness has covariance
\[
 C_w=C_m\,\overline{m(D)}+m(\xi)\overline{m(\zeta)}\,\overline{C_m}
 \preceq\frac{\lambda}{M}\operatorname{diag}(1-w^2+2\varepsilon).
\]
Indeed the first Schur product averages modulated tests (unchanged pointwise squared modulus), the second conjugates and multiplies by \(m\), so the diagonal weight is \((1+|m|^2)(1-|m|^2+\varepsilon)\le1-w^2+2\varepsilon\).

Each mask at level \(\ell\) carries a finite auxiliary law of primitive masks \(w_s\) with \(w=\EE_s w_s\). Put \(V_p=\EE_s w_s^2-w^2\), \(C_p=\EE_s(w_s-w)\otimes(w_s-w)\). Maintain the quadratic form inequalities
\begin{align}
 C_w&\preceq(\lambda/M)\operatorname{diag}(1-w^2+(\ell+2)\varepsilon),\label{rawdiag}\\
 C_p&\preceq(\lambda/M)\operatorname{diag}(V_p+\ell\varepsilon).\label{primdiag}
\end{align}
At level zero the first was just proved and the second is zero. For compression select same-level mask centers \(w_j\) by Lemma~\ref{mix}; their between-center variance \(V_b=\EE_jw_j^2-w^2\) has covariance bounded by \((\lambda/M)\operatorname{diag}(V_b+\varepsilon)\). Use arithmetic mixtures for both the exact witnesses and the primitive law. Then total covariance gives
\[
 C_w\preceq(\lambda/M)\operatorname{diag}(\EE_j[1-w_j^2]+V_b+(\ell+3)\varepsilon)
 =(\lambda/M)\operatorname{diag}(1-w^2+(\ell+3)\varepsilon).
\]
Also \(V_p=\EE_j V_{p,j}+V_b\), hence \(C_p\preceq(\lambda/M)\operatorname{diag}(V_p+(\ell+1)\varepsilon)\). Both bounds pass to level \(\ell+1\). Always \(V_p\le w(1-w)\).

Products also preserve the raw variance diagonal up to additive clips. For exact means \(u,v\),
\[
 C_{uv}=C_u v(D)+u(\xi)u(\zeta)C_v .
\]
The first Schur multiplication averages modulated tests, the second multiplies a test by \(u\), so diagonal weights \(1-u^2+e_u,1-v^2+e_v\) give \(1-(uv)^2+e_u+u^2 e_v\le1-(uv)^2+e_u+e_v\). Inductively a product \(U\) of at most \(P\) masks at levels \(\ell\le L_{\max}\) has covariance bounded by \((\lambda/M)\operatorname{diag}(1-U^2+P(L_{\max}+2)\varepsilon)\). This bounds its ordinary strong variance by \(\lambda[1+P(L_{\max}+2)\varepsilon]\).

For root comparison of a primitive \(w_s=|m_s|^2\), put \(A_t=e_t-m_s\). The centered covariance \(C_{m_s}=\EE_t A_t\otimes\overline{A_t}\) has
\[
 \|C_{m_s}\|_{L^2(\nu^2)}^2
 =\EE_{r,t}|\textstyle\int A_r\overline{A_t}d\nu|^2
 \le (\lambda/M)\int V_{m_s}(V_{m_s}+\varepsilon)d\nu\le2\lambda,
\]
by \eqref{standardized} with \(V_{m_s}=1-|m_s|^2\). Reverse triangle for complex moduli gives a primitive root covariance bound \(\|\sqrt{w_s(D)}-\sqrt{w_s(\xi)w_s(\zeta)}\|_2\le\sqrt{2\lambda}\).

For an arithmetic parent \(w\), write \(A=\EE_s w_s(\xi)w_s(\zeta)\), \(X=w(\xi)w(\zeta)\), \(Z=w(D)\). Reverse triangle in finite primitive \(L^2\) yields \(\|\sqrt Z-\sqrt A\|_2\le\sqrt{2\lambda}\). On \(S=\{\xi:w(\xi)\ge\tau_0\}\) put \(v_s=(w_s-w)/\sqrt w\), zero outside \(S\). If \(\ell\varepsilon/\tau_0\le1\), then \eqref{primdiag} gives \(\mathsf V=\EE_s v_s\otimes v_s\preceq(2\lambda/M)I\), and \(\EE_s\int v_s^2d\nu\le M\). Testing by \(v_t\) and averaging yields \(\|\mathsf V\|_2^2\le2\lambda\). On \(S\times S\), \(|\sqrt A-\sqrt X|\le|A-X|/\sqrt X=|\mathsf V|\). Consequently
\begin{equation}\label{rootcov}
 \|\sqrt Z-\sqrt X\|_{L^2(S\times S)}\le2\sqrt{2\lambda}.
\end{equation}
Only this high-high bound will be needed.

\section{Full gates and weighted self-charge}
Fix \(\gamma=1/20\) and choose the parameters
\begin{gather}
 h=\lfloor M/\gamma\rfloor+1,\quad q_0=4h+2,\quad P=(h+1)q_0,\nonumber\\
 c_g=1/1000,\quad\eta=(100000M)^{-1},\quad L_{\max}=\lfloor M/\eta\rfloor,\nonumber\\
 \delta=\tau_0=10^{-12}M^{-4},\quad L=\log((1+\delta)/\delta),\quad
 \lambda=\frac{c_\alpha^2}{M^2},\quad
 \varepsilon=\frac{\tau_0}{10P(L_{\max}+2)}.
 \label{params}
\end{gather}
Choose absolute \(c_\alpha\le10^{-6}\) sufficiently small. All products of at most \(P\) masks have ordinary variance \(\kappa_U^2\le2\lambda\le10^{-6}\) by \eqref{rawdiag} and the product calculation. Thus they are good by \eqref{rawgood}. Also \(L_{\max}\varepsilon/\tau_0\le1/10\) and \(\log((1+\varepsilon)/\varepsilon)=O(\log(2M))\).

Define \(r(x)=(x+\delta)/(1+\delta)\) for \(0\le x\le1\), so \(1\ge r(x)\ge x\) and \(|r(x)-x|\le\delta\). For a mask \(w\) put \(v=r(w)\). Define the entire path from 1 to the \emph{raw} \(w\) by
\[
 \mathcal P_w(t)=
 \begin{cases}
 v^t,&0\le t\le1,\\
 (2-t)v+(t-1)w,&1\le t\le2 .
 \end{cases}
\]
Thus \(1\ge \mathcal P_w\ge w\), its first-segment derivative is bounded by \(L\), and its last-segment derivative by \(\delta\). The last segment is essential: the endpoint is the raw mask, not its regularized value.

Fix a raw base \(W_0\), and use \(d\nu_0=W_0d\nu\) only for mass drop; all covariance, novelty and entropy potentials use the unweighted \(\nu=|\mu|\). Consider a finite list of masks \(w_i\). For a set \(K\) write
\[
 E_K=W_0\prod_{i\in K}w_i,\quad f_K=f_{E_K}.
\]
Only bases of depth at most \(h\) and products with at most \(q_0\) further factors occur; the total factor count is at most \(P\). For \(0\le\tau\le1\), define
\[
 a_i(\xi,\zeta;\tau)=v_i(\xi)^\tau v_i(\zeta)^\tau,\qquad
 b_i(D;\tau)=r(w_i(D))^\tau,\qquad
 R_i(\xi,\zeta)=\max_{0\le\tau\le1}|a_i-b_i|.
\]
The continuous function \(R_i\) lies in \([0,1]\). For a nonnegative multiplier \(w\), put
\begin{equation}\label{novfun}
 N_i(w)=\iint R_i(\xi,\zeta)\sqrt{w(\xi)w(\zeta)}\,d\nu(\xi)d\nu(\zeta).
\end{equation}
It is concave in \(w\), because \(\sqrt{(\EE w_j(\xi))(\EE w_j(\zeta))}\ge\EE\sqrt{w_j(\xi)w_j(\zeta)}\) by Cauchy--Schwarz.

\begin{lemma}[Weighted self-charge]\label{self}
Every raw mask at level \(\ell\le L_{\max}\) with the diagonal primitive hierarchy satisfies \(N_i(w_i)<1/10000\).
\end{lemma}
\begin{proof}
For \(u,v\in[0,1]\) and \(0\le p\le2\), the uniform scalar inequality
\[
 u\,|u^p-v^p|\le2|u-v|
\]
follows from \(1-t^p\le2(1-t)\) for \(0\le t\le1\), by dividing by the larger of \(u,v\). The exponent-zero and zero-input cases follow directly. Set \(x=w_i(\xi)\), \(y=w_i(\zeta)\), \(X=xy\), and \(Z=w_i(D)\). The regularizer has the exact product defect
\[
 r(x)r(y)-r(X)=-\frac{\delta(1-x)(1-y)}{(1+\delta)^2}.
\]
Insert \(r(X)^\tau\) between \(a_i\) and \(b_i\). Since \(\sqrt X\le\sqrt{r(x)r(y)}\), the first discrepancy, weighted by \(\sqrt X\), is at most
\[
 2|\sqrt{r(x)r(y)}-\sqrt{r(X)}|\le2\sqrt\delta .
\]
Since \(\sqrt X\le\sqrt{r(X)}\), the second discrepancy is at most
\[
 2|\sqrt{r(X)}-\sqrt{r(Z)}|\le2|\sqrt X-\sqrt Z|.
\]
The last inequality uses the \(1\)-Lipschitz map \(t\mapsto\sqrt{(t^2+\delta)/(1+\delta)}\) on \([0,1]\); its derivative is at most one. Both bounds are uniform in \(\tau\). On \(S\times S\) use \eqref{rootcov}; on its complement the weighted integrand is at most \(\sqrt{\tau_0}\) since \(R_i\le1\). Thus
\[
 N_i(w_i)\le M^2\sqrt{\tau_0}+2M^2\sqrt\delta+4M\sqrt{2\lambda}
 \le3\cdot10^{-6}+4\sqrt2 c_\alpha<1/10000.
\]
The small absolute clip is never divided by an arbitrarily small mean.
\end{proof}

For each old index \(i\), use the following test kernels, where \(U=E_K\):
\begin{equation}\label{kernels}
 \mathcal Q=U(D)(a_i-b_i)C .
\end{equation}
Here \(i\notin K,\ |K|\le q_0-1\), and \(C=1\), or either \(a_l(\xi,\zeta;\sigma)\) or \(b_l(D;\sigma)\) for \(l\ne i\), \(l\notin K,\ |K|\le q_0-2\). Both partner choices occur. Crucially,
\[
 |\mathcal Q|\le R_i(\xi,\zeta).
\]
Mesh each exponent in \([0,1]\) at step at most \(1/[1600M^2(1+L)]\), including endpoints. Let the open gate \(G_i\) consist of all \(x\) for which \(|\iint e^{ixD}\mathcal Q\,d\mu\,d\bar\mu|<1/100\) for \emph{every} mesh kernel \eqref{kernels}. Bounds on the exponent derivatives (\(4LM^2\) times the sum of the parameter changes) show that all continuous test parameters on this gate have absolute integrals at most \(2/100\).

\begin{lemma}[Full local squares]\label{squares}
For \(i\notin K\) and \(|K|\le q_0-1\), on \(G_i\) all the corresponding paths \(f_{E_K \mathcal P_{w_i}(t)}(x)\), \(0\le t\le2\), have modulus \(>.9\). For distinct \(i,l\notin K\) and \(|K|\le q_0-2\), on \(G_i\cap G_l\) all corresponding two-parameter squares
\(f_{E_K \mathcal P_{w_i}(t)\mathcal P_{w_l}(s)}(x)\), \(0\le t,s\le2\), have modulus \(>.9\).
\end{lemma}
\begin{proof}
For the first segments compare the squared modulus with the integrand \(U(D)b_i b_l\), using
\[
\begin{split}
 U_{\rm pair}a_i a_l-U(D)b_i b_l
  ={}&(U_{\rm pair}-U(D))a_i a_l\\
    &+U(D)[(a_i-b_i)a_l+b_i(a_l-b_l)],\qquad
 U_{\rm pair}=U(\xi)U(\zeta).
\end{split}
\]
The comparison integrates to one by \eqref{atom}. The final two terms are the full gate errors, at most \(.04\). The first term is separable in its multiplier: \(a_i a_l=g(\xi)g(\zeta)\) with \(0\le g\le1\). Writing \(U=\EE_t e_t\), its signed integral is exactly
\[
  |\EE_t f_g(x+t)|^2-\EE_t|f_g(x+t)|^2,
\]
the negative translation variance. Its absolute value is at most \(\kappa_U^2\le10^{-6}\). This reversed telescope avoids an absolute pair-covariance loss. With a single factor the same argument uses \(C=1\). The seams change complex values by at most \(2M\delta\), since the multipliers remain bounded by one. The resulting modulus is \(>.9\) throughout the paths and squares.
\end{proof}

This lemma deliberately gives no nonvanishing assertion outside a gate. Its entire-square conclusion, rather than just nonzero corner or edge values, will imply exact consistency of lifted phase increments.

\section{Joint hit selection and the finite mask list}

For the current list let \(\mathcal H=\R\setminus\bigcup_iG_i\), a closed hit set. A new mask must retain positive novelty \(N_i\) for every old mask, while itself having small strong variance. The next lemma achieves both in a single partition tree.

\begin{lemma}[Joint hit entropy]\label{joint}
For a finite family of distinct points of \(\mathcal H\), let \(T\ge1\) be the fixed upper bound on the current number of mesh tests (when the list is empty there are no tests or macro steps). With the fixed parameters above, there is a subfamily of relative size at least
\[
 v=\exp[-C(M^2\lambda^{-1}\log((1+\varepsilon)/\varepsilon)
       +M^2\log(2M)\log(2+T))]
\]
whose exact mean \(m\) satisfies \eqref{standardized} and
\(N_i(|m|^2)\ge c_g\) for every old \(i\).
\end{lemma}
\begin{proof}
We first give the convex estimate used for the large partition steps. Let \(z,z'\in\mathbb C\) have moduli \(a,b\le1\), put \(p=1+1/\log(4M)\in(1,2)\), and let \(\Phi(z)=|z|^p\). Its Bregman divergence (the difference from its affine tangent at \(z\)) is nonnegative and is at least
\[
 b^p-a^p-pa^{p-1}(b-a).
\]
This follows by Cauchy--Schwarz for the radial derivative, with derivative zero at \(z=0\). For \(b>2a\) it is at least \((p-1)b^p/16\): integrate the scalar second derivative \(p(p-1)t^{p-2}\) times \((b-t)\) over \([b/2,3b/4]\) (the zero case is immediate). If \(b\ge\epsilon=10^{-5}M^{-2}\), then \(b^{p-1}\) is bounded below by an absolute positive constant. Thus the divergence is at least \(c b/\log(2M)\) on this relative-amplitude region.

Start a partition tree of nonempty point families, each uniform conditional on its node, with \(m\) its mean. If \eqref{standardized} fails, use the binary split of Lemma~\ref{mix}; its entropy is at most \(16M/\lambda\) times the increase of \(\mathcal L\). If \eqref{standardized} passes but \(N_i(|m|^2)<.001\) for some old \(i\), perform the following \emph{macro step}. Every point of the node fails an \(i\)-test of absolute value at least \(.01\). Partition by one such test and one of 16 angular sectors of its complex value, at most \(16T\) bins. In each bin, retain the entire binary strong-refinement tree until all its descendant leaves satisfy \eqref{standardized}. Each descendant mean \(m'\) then has the chosen average test of modulus \(>.009\), as \(.01\cos(\pi/16)>.009\). Lemma~\ref{polar} replaces \(m'(D)\) by \(m'(\xi)\overline{m'(\zeta)}\) at cost \(M\sqrt{2\lambda}<.001\); the kernel bound after \eqref{kernels} therefore gives \(N_i(|m'|^2)>.008\).

The macro is a proper refinement: one bin would already have a strong-good parent satisfying this same novelty estimate, a contradiction. Every ordinary weak split is proper. Recurse on the resulting strong-good descendants until both properties hold. This gives a finite tree, since singleton families satisfy the properties.

To quantify a macro, fix one descendant, put \(a=|m|\), \(b=|m'|\), and \(E=\{\xi:b(\xi)>2a(\xi)\}\). The common kernel \(R_i\le1\) implies
\[
 .008<N_i(|m'|^2)
 \le 4N_i(|m|^2)+2M\int_E b\,d\nu ,
 \qquad \int_E b\,d\nu>.002/M .
\]
Indeed outside the two \(E\)-strips in the pair plane the product of the new moduli is at most four times the old product. Discarding \(b<\epsilon\) costs at most \(M\epsilon=10^{-5}/M\). The integrated Bregman gain of each descendant is therefore at least \(c/(M\log(2M))\). The weighted barycenter of \emph{all} descendants is exactly \(m\), so upon averaging the tangent terms cancel. It follows that the expected increase of the potential \(\int|m|^p d\nu\) in each macro is at least \(c/(M\log(2M))\).

This convex potential lies in \([0,M]\). The full macro entropy is its first-bin entropy plus probability-weighted inner standardized refinements. Lemma~\ref{mix} prices these by the increase of \(\mathcal L\); the first partition also has nonnegative expected \(\mathcal L\) gain. Thus macro entropy is at most \(\log(16T)+(16M/\lambda)\Delta_{\mathcal L}\). Charge the first term to the preceding expected convex-potential gain, obtaining the combined potential
\[
 (16M/\lambda)\mathcal L+
 C M\log(2M)\log(2+T)\int|m|^p d\nu .
\]
The same charging inequality holds at an ordinary standardized split by convexity of the second term. The one-child principle telescopes this potential along proper descendant descent; its range length is bounded by the exponent in \(v^{-1}\), proving the selection.
\end{proof}

\subsection*{Append and compress}
A depth-\(d\) base \(W_0\) is a raw product of at most \(d q_0\) masks, each carrying the hierarchy \eqref{rawdiag}--\eqref{primdiag} at a level at most \(L_{\max}\) with the same \(\lambda,\varepsilon\), with \(\int W_0d|\mu|\le M-d\gamma\). Depth \(h\) is vacuous. Let \(\rho=\rho_{p_\varnothing}\) be the defect of its good transform. A family is separated if its distinct members have \(\rho\)-distance greater than \(b_0=2\pi\). We maintain, in creation order with integer levels \(\ell_i\ge0\),
\begin{align}
 \int(1-w_i)d\nu_0&\ge\gamma,\label{drop}\\
 N_i(w_j)&\ge c_g\quad(i<j),\label{nov}\\
 \Psi(w_i)=\int\sqrt{w_i}\,d\nu&\ge\ell_i\eta,\label{pot}\\
 \text{covariance bounds}&\ \eqref{rawdiag},\eqref{primdiag}.\label{varbudget}
\end{align}
Higher-level masks precede lower-level ones. The potential is bounded by \(M\), so all levels are at most \(L_{\max}\), the ordinary strong variance budget is within \(2\lambda\), and each raw mask carries its primitive mixture with the diagonal bounds of Section~3.

For an append, apply Lemma~\ref{joint} to sufficiently many separated hits, leaving at least 20 distinct points. The raw mask \(w=|m|^2\) of their mean is an exact nonnegative mean, with the level-zero diagonal bounds, and has the required novelty. Its primitive representation is the one-point law. Apply Lemma~\ref{massdrop} and its averaged consequence to \(\sigma=W_0\mu\) for the mass drop. Append at level zero.

For compression, select at least 20 same-level masks by Lemma~\ref{mix}, with arithmetic mean \(\bar w\). We check a promotion by one level.

For a selected distinct pair \(i<j\) put \(a=\sqrt{w_i}\), \(b=\sqrt{w_j}\) and \(E=\{b>2a\}\). Lemma~\ref{self} and \eqref{nov} give
\[
 .001\le N_i(w_j)\le4N_i(w_i)+2M\int_E b\,d\nu,
 \qquad \int_E b\,d\nu\ge3/(10000M).
\]
On \(E\),
\[
 \sqrt{(a^2+b^2)/2}-(a+b)/2\ge b/25;
\]
the ratio decreases as \(a/b\) rises to \(1/2\), where it is \(\sqrt{5/8}-3/4>1/25\). Elsewhere the gap is nonnegative. For independent uniform indices \(i,j\) of the selected family, concavity of the square root and probability of distinct indices at least \(19/20\) give
\[
 \begin{split}
 \Psi(\bar w)-\EE_i\Psi(w_i)
 &\ge\EE_{i,j}\int\left[\sqrt{(w_i+w_j)/2}
                      -(\sqrt{w_i}+\sqrt{w_j})/2\right]d\nu\\
 &\ge (19/20)\,3/(250000M)>\eta .
 \end{split}
\]
Thus \(\Psi(\bar w)\ge(\ell+1)\eta\), and the diagonal covariance invariants pass to level \(\ell+1\). Delete all masks at level \(\ell\) and below and append \(\bar w\) at level \(\ell+1\). Every retained mask has level greater than \(\ell\) and therefore precedes the selected masks; hence novelty against them persists by concavity of \(N_i\); mass drop persists by linearity. The concave potential in compression and the convex potential in hit selection are distinct arguments.

\subsection*{Termination with all parameters fixed}
Set \(R=\lceil20/u(\lambda,\varepsilon)\rceil\), \(J=(L_{\max}+1)(R+1)+1\); call a level full when it contains \(R\) masks. For lists of length at most \(J\), the number of mesh tests is at most \(T=C(J+1)^{q_0+2}(m_0+1)^2\), where \(m_0=O(M^2(1+L))\) is the mesh size. Fix \(N_0=\lceil20/v\rceil\) before list growth. Start empty; append only if the hit set has \(N_0\) separated points, and compress any full level before another append. A promotion can increase only the target level count and deletes all counts below it; if this target becomes full, compress again before appending. The vector of level counts, read from highest to lowest, strictly increases lexicographically at each operation and stays bounded. Compression beyond \(L_{\max}\) contradicts \eqref{pot}. Hence the process terminates with a list of length at most \(J\) and no \(N_0\)-separated subset of its hit set. Recompute all gates using current partners after every operation.

\section{Coherent grouped phase cancellation}
For the terminal list choose continuous arguments \(p_K\) of \(f_K\). For \(A\subseteq[j]\) scan its indices in increasing order, accepting the smallest element of $A$ if nonempty and accepting a later index \(i\) when \(\int E_K(1-w_i)d|\mu|>\gamma\), where \(K\) consists of the indices already accepted. Call the final accepted set \(K(A)\). There are at most \(h\) accepted indices; \(K(\varnothing)=\varnothing\) only. Monotonicity of the raw products gives
\begin{equation}\label{skip}
 \int E_K(1-w_i)\,d|\mu|\le\gamma
 \quad(K(A)\subseteq K\subseteq A,\quad i\in A\setminus K).
\end{equation}

For an edge \((K,i)\) let \(a_{K,i}(x)\) be minus the continuous argument increment along \(f_{E_K \mathcal P_{w_i}(t)}(x)\), \(0\le t\le2\), whenever that path is nonzero. These angles are continuous on the corresponding domains, congruent to \(p_K-p_{K+i}\) mod \(2\pi\), and bounded by \(C M(1+L)\) on globally skipped edges \eqref{skip} and gated edges \(x\in G_i\). For skipped edges the path remains \(\gamma\)-close to its starting transform, since \(\mathcal P_{w_i}\ge w_i\).

For the square formed by two edges, the two sums of canonical angles agree exactly whenever the entire square is nonzero. All needed cases satisfy this: two globally skipped edges are jointly within \(2\gamma\le1/4\) of their starting transform; one skipped edge at the base of a gated edge is a perturbation of its nonzero path by at most \(\gamma\); two gated edges satisfy Lemma~\ref{squares}. The argument has a continuous lift on the simply connected square, proving equality of the two sums. This avoids incorrectly inferring coherence from just the nonzero boundary.

For \(K(A)\subseteq K\subseteq A,\ |K|\le q_0\), let \(s_A(K)\) be the sum over a chain adding the missing elements to \(K(A)\). All edges are globally skipped; the square rule gives order independence, continuity, and
\(p_{K(A)}\equiv p_K+s_A(K)\pmod{2\pi}\).
For \(b\notin A,\ x\in G_b\), form any
\[
 K(A)\cup K(A+b)\cup\{b\}\subseteq L'\subseteq A+b,\quad |L'|\le q_0 ,
\]
and set \(e_{A,b}=s_A(L'\setminus b)+a_{L'\setminus b,b}-s_{A+b}(L')\).
It is independent of \(L'\): compare each admissible set with the smallest admissible set by adjoining one index at a time, within that set's cardinality bound. Adjoining \(i\) changes the expression by the difference of the two edge sums of the square of \(i\) and \(b\), where \(i\) is globally skipped at base \(L'\setminus b\) and \(b\) gated. Consequently
\[
 e_{A,b}\equiv p_{K(A)}-p_{K(A+b)}\pmod{2\pi},\qquad
 |e_{A,b}|\le C q_0M(1+L).
\]
On \(G_b\cap G_c\) for distinct \(b,c\notin A\),
\begin{equation}\label{coh}
 e_{A,b}+e_{A+b,c}=e_{A,c}+e_{A+c,b}.
\end{equation}
Indeed use the union of \(\{b,c\}\) and the four accepted sets for \(A,A+b,A+c,A+b+c\), of size at most \(4h+2=q_0\). In the two sums the intervening \(s\) terms cancel; the remaining comparison is the square of the two gated edges \(b,c\), at the union with both omitted. This square is nonzero by Lemma~\ref{squares}.

Define \(q=\sum_{A\subseteq[j]}(-1)^{|A|}p_{K(A)}\) and
\(\Sigma_b=\sum_{A\not\ni b}(-1)^{|A|}e_{A,b}\) on \(G_b\).
The continuous integer \((q-\Sigma_b)/(2\pi)\) is locally constant.
Pairing \(A\) with \(A+c\) in \(\Sigma_b\), and \(A\) with \(A+b\) in \(\Sigma_c\), proves \(\Sigma_b=\Sigma_c\) on their overlap by \eqref{coh}. The locally constant integers thus glue, and one such integer is constant on every interval missing \(\mathcal H\).

We need the size of the sums, not just their coherence. For fixed accepted set \(K\), the fiber \(\{A:K(A)=K\}\) is a Boolean subcube or empty: the earlier accepted set is determined by \(K\); if \(K\ne\varnothing\), every index below \(\min K\) must be excluded (it would be accepted as the smallest element if included); each other absent-from-\(K\) index must be excluded if it would trigger acceptance and is otherwise free, while all \(K\) indices must be included and accepted. These constraints are sufficient by induction over the scan. Every free coordinate cancels the alternating sum. Therefore, with \(B=(J+1)^{h+1}\),
\[
 q=\sum_{|K|\le h}c_Kp_K,\quad c_K\in\{0,1,-1\},\quad c_\varnothing=1,
 \qquad \#\{K\}\le B.
\]
The local correction \(e_{A,b}\), computed with the smallest admissible \(L'\), depends only on the ordered pair \((K(A),K(A+b))\). Its fiber in coordinates other than \(b\) is an intersection of two subcubes, hence also a subcube or empty, with alternating coefficient \(0,\pm1\). Thus at most \(B^2\) distinct corrections enter \(\Sigma_b\), each with modulus bounded above, and the glued integer gives
\begin{equation}\label{localosc}
 \osc q\le C q_0 M(1+L)B^2
 \quad\text{on every interval disjoint from }\mathcal H .
\end{equation}
This grouped cancellation is essential: summing all \(2^j\) terms would lose the single-exponential estimate.

\section{A quadratic covering lemma and completion}
\begin{lemma}\label{cover}
Let \(q:\R\to\R\) be uniformly continuous, \(r(t)=\osc_x(q(x+t)-q(x))\), and \(b\ge1\). Suppose the closed set \(\mathcal H\) is covered by \(n\) translates of the closed \(r\)-ball of radius \(b\), and \(\osc q\le b\) on every interval missing \(\mathcal H\). Then \(\sup r\le32 n(n+2)b\) if \(\mathcal H\ne\varnothing\); if \(\mathcal H=\varnothing\), then \(\sup r\le2b\).
\end{lemma}
\begin{proof}
The function \(r\) is finite, even, continuous and subadditive by uniform continuity and increment chaining. The empty case is immediate. Otherwise set \(R=16(n+1)b\). If \(\sup r\le R\) the claim holds. If not, choose the first \(v>0\) with \(r(v)=R\), so \(r(t)\le R\) on \([-v,v]\). Some length-\(v\) increment has modulus \(>R/2-b\). Negating \(q\) if necessary, find \(y\) with \(q(y+v)>q(y)+(8n+7)b\). Each of the \(n+1\) levels \(q(y)+(6i+2)b,\ i=0,\ldots,n\), is attained on this interval and is within \(b\) of \(q(z_i)\) for some hit \(z_i\) in it: if an attaining point is outside \(\mathcal H\), follow its complementary interval to a boundary hit and use continuity. There is at least one hit, since otherwise the total oscillation is at most \(b\). Distinct \(q(z_i)\) differ by at least \(4b\). Two hits share a covering ball. Their distance \(u\in(0,v]\) satisfies \(r(u)\le2b\) but some length-\(u\) increment has magnitude at least \(4b\). Thus every length-\(u\) increment has magnitude at least \(2b\), and every closed length-\(u\) interval contains a hit. Given \(t\), choose a hit in \([t,t+u]\), so \(t\) is within \(r\)-distance \(R+b\) of an original covering center. These enlarged closed balls now cover all of \(\R\). If \(r(t)>2n(R+b)\), the intermediate-value theorem supplies \(n+1\) points whose \(r\)-values divide \([0,r(t)]\) into \(n\) equal parts. Two points share an enlarged ball; the subadditive and even defect then makes their \(r\)-values differ by at most \(2(R+b)\), contradicting the spacing. Hence \(r(t)\le2n(R+b)\le32n(n+2)b\).
\end{proof}

We prove by descending induction on \(d\) that all bases at depth \(d\) have \(\rho_{p_\varnothing}\le C_d\). Set \(C_h=0\) (vacuous). Fix depth \(d\); construct its terminal list. For every nonempty \(|K|\le h\), \(E_K\) is directly a base of depth \(d+1\), by \eqref{drop}, with at most \((d+1)q_0\) factors and a drop of at least \(\gamma\). Hence the grouped sum satisfies \(|\rho_q-\rho|\le B C_{d+1}\).

A maximal separated subset of the terminal hit set has size \(n<N_0\); it covers \(\mathcal H\) in the \(\rho\)-metric at radius \(b_0\). In the \(\rho_q\)-metric the covering radius is at most \(b_0+BC_{d+1}\). By \eqref{localosc}, the local oscillation is also bounded by
\[
 b_1=2B^2(C_{d+1}+D_0),\qquad D_0=b_0+Cq_0M(1+L)+1.
\]
Apply Lemma~\ref{cover}; a valid recurrence is
\[
 C_d=A_0(C_{d+1}+D_0),\qquad
 A_0=64(N_0+2)^2B^2+B .
\]
Therefore \(C_0\le(A_0+1)^hD_0\).

For the numerical exponent,
we have \(h,q_0=O(M)\), \(L_{\max}=O(M^2)\), \(\lambda\asymp M^{-2}\) and \(\log((1+\varepsilon)/\varepsilon)=O(\log(2M))\). In particular
\[
\begin{array}{ll}
 \log(u(\lambda,\varepsilon)^{-1}),\,\log(J+1)& O(M^4\log(2M)),\\
 \log(2+T)& O(M^5\log(2M)),\\
 \log(2+N_0)& O(M^7\log^2(2M)),\\
 \log B& O(M^5\log(2M)),\\
 \log(A_0+1)& O(M^7\log^2(2M)).
\end{array}
\]
Also \(D_0=O(M^2\log(2M))\). Multiplying by the induction depth \(h=O(M)\) gives \(\log(2+C_0)=O(M^8\log^2(2M))\). Depth zero is the original transform \(W_0=1\). This proves Theorem~\ref{main}.

\section{Near-unit transfer by polynomial comparison}
The exact convolution identity cannot be replaced by a claim of small convolution total variation when only the amplitude is close to one. We use a uniform polynomial estimate instead.

\begin{theorem}\label{nearunit}
There are absolute constants \(c_\star,C_\star>0\) such that
\[
 \|\mu\|\le M,\ M\ge1,\qquad
 \sup_x\bigl||\widehat\mu(x)|-1\bigr|\le e^{-c_\star M^2\log(2M)}
 \quad\Longrightarrow\quad
 \log(2+D(p))\le C_\star M^8\log^2(2M)
\]
for any continuous argument of its Fourier transform.
\end{theorem}
\begin{proof}
Write \(\omega\le1\) for the amplitude error and \(\sigma=\mu*\widetilde\mu\). Exact unimodularity entered the preceding proof only through \eqref{rawgood} and \eqref{atom}. Then \(\|\sigma\|\le M^2\) and \(\|\widehat\sigma-1\|_\infty\le3\omega\). The only comparison functions used in the exact identity are \(U(D)\), \(U(D)b_i(D)\) and \(U(D)b_i(D)b_l(D)\), with \(U\) an exact mean and \(b_i(D)=g(w_i(D))\) for \(g(x)=r(x)^\tau\), \(0\le\tau\le1\).

The needed polynomial estimate follows from an elementary binomial factorization; no contour shift is necessary. For \(0<\delta\le1\), put
\[
 \rho=\frac{\sqrt{1+\delta}-\sqrt\delta}{\sqrt{1+\delta}+\sqrt\delta}.
\]
Then \(0\le\rho<1\) and \(1-\rho\ge\sqrt\delta/2\). For \(x\in[0,1]\), choose \(|z|=1\) with \(\Re z=2x-1\). Direct multiplication gives
\[
 \frac{\delta+x}{1+\delta}=\left|\frac{1+\rho z}{1+\rho}\right|^2.
\]
Since \(\Re(1+\rho z)>0\), for \(0\le\tau\le1\) the desired power is
\(\left|(1+\rho z)^\tau/(1+\rho)^\tau\right|^2\).
The binomial recurrence gives \(|\binom\tau k|\le1\) for all \(k\); hence its series truncated before degree \(n\) has error at most \(\rho^n/(1-\rho)\), uniformly on the unit circle. Normalizing by \((1+\rho)^\tau\ge1\) and taking the squared modulus multiplies this error by at most three once the tail is at most one.

Writing the squared modulus as a real double sum replaces \(\Re z^{i-j}\) by \(T_{|i-j|}(2x-1)\). This is a real polynomial of degree at most \(n-1\); the Chebyshev recurrence \(T_{k+1}=2(2x-1)T_k-T_{k-1}\) bounds the absolute coefficient sums by \(7^{k+1}\). The polynomial therefore has coefficient sum at most \(n^2 7^n\), independently of \(\tau\). Shift its constant term to make \(P_\tau(1)=1\), at most doubling the uniform error. Take
\[
 n=\lceil C'\delta^{-1/2}\log(2M)\rceil=O(M^2\log(2M))
\]
for a sufficiently large absolute \(C'\), using \(\rho^n\le e^{-n(1-\rho)}\). The uniform error is at most \(10^{-5}M^{-2}\) and the absolute coefficient sum is at most \(\exp(Cn)\). No positivity of the coefficients is required.

Substitution of these polynomials for at most two \(b\)-factors, keeping \(U\) unchanged, gives a comparison function with uniform error at most \(3\cdot10^{-5}M^{-2}\) and a representing complex measure of total variation at most \(\exp(C''M^2\log(2M))\), total mass one. Each raw \(w_i\) is an exact probability-measure transform, so its monomials are probability convolution powers. By Fubini against \(\sigma\), the comparison integral error is at most
\[
 3\cdot10^{-5}+3\omega\exp(C''M^2\log(2M))<.001
\]
when \(c_\star\) is sufficiently large.

All raw means remain good by the variance identity with additional error \(3\omega\). The diagonal primitive hierarchy, weighted self-charge, entropy selection, signed variance and mass-drop lemma were independent of exact unimodularity; the latter needs only the bounded good base transform. The full-square comparison still has error at most \(.04+10^{-6}+.001\) before the seams, so all nonvanishing margins survive. The remaining path, list, grouping and covering arguments apply unchanged. This proves the result without assuming small convolution total variation.
\end{proof}

\section{Compact connected abelian groups}

The following dimension-free statement transfers the exact theorem directly, without using the near-unit theorem. The robust version follows by the same restriction using Theorem~\ref{nearunit}. The qualitative decomposition into a character and a continuous logarithm is the classical Bohr--van Kampen theorem \cite{vanKampen,Gorin}; only the quantitative oscillation is at issue here.

\begin{corollary}\label{compact}
For any compact connected Hausdorff abelian group \(G\), let \(f\in A(G)\), \(\|f\|_A\le M\), \(M\ge1\), and \(\||f|-1\|_\infty\le e^{-c M^2\log(2M)}\) with sufficiently large absolute \(c\). There is a unique character \(\chi\) and a real continuous \(q\) (unique modulo a constant integral multiple of \(2\pi\)) with
\[
 f/|f|=\chi e^{iq},\qquad\osc_G q\le e^{CM^8\log^2(2M)}.
\]
In particular if \(F:G\to\T\) is continuous and not a scalar multiple of a character, its continuous phase after character removal has positive oscillation \(d\), and
\(\|F^n\|_A\ge c'[\log(|n|d)/[\log\log(3+|n|d)]^2]^{1/8}\) for every sufficiently large \(|n|d\).
The constants are independent of dimension and metrizability.
\end{corollary}
\begin{proof}
The nonzero Fourier coefficients of \(f\) have countable support (only finitely many exceed any fixed positive threshold). Let \(\Gamma\) be the countable subgroup of the character group generated by this support. It is torsion-free by connectedness. Evaluation gives a surjection \(G\to\widehat\Gamma\): its compact image is a closed subgroup with trivial annihilator, by character separation and Pontryagin duality. Hence \(f\) descends exactly to \(g\) on \(\widehat\Gamma\), with the same Wiener norm and amplitude bound.

The natural embedding \(\Gamma\to\mathbb Q\otimes_{\mathbb Z}\Gamma\) is injective, since \(\Gamma\) is torsion-free. The rational vector space on the right has at most countable dimension, so map a rational basis to a rationally independent subset of \(\R\) (chosen successively outside the countable span). We obtain an injective homomorphism \(a:\Gamma\to\R\). Its dual line \(y_t(\gamma)=e^{ita(\gamma)}\) is dense in \(\widehat\Gamma\), since its annihilator is trivial. On this line \(g(y_t)\) is precisely the Fourier transform of the finite complex measure
\[
\mu=\sum_{\gamma\in\Gamma}\widehat f(\gamma)\,\delta_{a(\gamma)} .
\]
Distinct support points give exactly \(\|\mu\|=\|f\|_A\); no Fourier truncation is required.

For completeness, the qualitative character-plus-real-logarithm decomposition of any continuous unit-valued function on a compact connected abelian group follows by uniformly approximating it within \(1/4\) by a character polynomial, using Stone--Weierstrass. The polynomial factors through a surjection onto a finite torus because a finitely generated torsion-free abelian group is free. Its continuous argument on the Euclidean cover has constant integral period increments by continuity; after subtracting the integer character carrier the argument is periodic. The ratio of the original function to this nonzero polynomial lies in the disk \(|z-1|<1/2\), so its principal argument provides the continuous correction. This yields the classical qualitative decomposition, with no quantitative estimate needed.

Apply it to \(g/|g|=\chi_\Gamma e^{iq_\Gamma}\). An argument on the dense line is \(p(t)=t a(\gamma_0)+b(t)\), \(b(t)=q_\Gamma(y_t)\), where \(\gamma_0\in\Gamma\) represents \(\chi_\Gamma\). For each increment of the bounded function \(b\), its infimum is at most zero and its supremum at least zero (otherwise repeated increments contradict boundedness). Consequently
\[
 |b(y)-b(x)|\le \rho_b(y-x)\le D(p).
\]
Use Theorem~\ref{main} for exact unit modulus, or Theorem~\ref{nearunit} for the stated robust hypothesis. Density and continuity give \(\osc_{\widehat\Gamma}q_\Gamma=\osc_\R b\); pulling back through the surjection preserves this bound.

A character with a continuous real logarithm is trivial: normalize the logarithm at the identity, and its additive defect is a continuous integral multiple of \(2\pi\) on the connected product, hence zero. A continuous homomorphism from a compact group to \(\R\) is zero. Two continuous real lifts then differ by a constant integral multiple of \(2\pi\). This proves uniqueness. Apply the qualitative decomposition to \(F\) even if its Wiener norm is infinite, and apply the exact quantitative theorem separately to each power whose norm is finite. Uniqueness identifies its bounded phase as \(nq\) modulo a constant. Inverting the real-line bound proves the stated rate. Infinite norms satisfy it automatically.
\end{proof}

\section{Limits of the result}
The proof distinguishes the Fourier norm of a single power from a collection of such norms. The exact and near-unit real-line theorems, the circle-power consequence, and the general compact-group Corollary~\ref{compact} are formalized end to end in Lean 4.36, using finite complex measures, global phase defects and actual Haar Fourier coefficients. The compact-group formalization proves character separation internally and includes the unique carrier, the phase modulo a constant integral turn, and the attained phase oscillation in the signed-power bound. The companion theorem map and source record kernel checks using only the standard axioms. Formal verification certifies logical correctness of the formalized statements and does not substitute for external peer review or priority clearance. The proof uses neither phase differentiability nor bounded neighboring powers. The quantitative exponent is still nonoptimal; in particular the theorem does not settle whether \(\|F^n\|_A\gtrsim_F\log|n|\) at every large individual power. The near-unit tolerance is \(\exp(-CM^2\log(2M))\), not a polynomial tolerance. The real-line argument uses interval connectedness to control argument increments, select antipodal phases after Lemma~\ref{massdrop}, glue locally constant integers, and apply Lemma~\ref{cover}; the compact-group transfer uses connectedness of the compact group, hence torsion-freeness of its character group. The compact-group statement requires connectedness: a noncharacter on a disconnected group can take finitely many values and have periodic powers.

The formal proof yields explicit constants, which we made no attempt to optimize: \(C=C_\star<10^{86}\) in Theorems~\ref{main} and~\ref{nearunit}, and \(c_\star=3\cdot10^{12}\). With the explicit constant from the elementary inversion, the displayed lower bound in Corollary~\ref{circle} exceeds the trivial bound \(\|e^{in\varphi}\|_{A(\T)}\ge1\) only when \(\log(|n|d)\) exceeds about \(1.5\times10^{91}\). The result is therefore asymptotic in nature.

\paragraph{Formalization and acknowledgment.}
The accompanying Lean source and theorem map are available at the \href{https://github.com/jjtripodo-lgtm/beurling-helson-every-power-lean/tree/5e4580500fd421590f17ee432c80c4df34099a7c}{pinned public proof repository}. The proofs, manuscript and Lean formalization were developed with AI assistance under the author's direction. The four principal results were independently checked using Lean and the protected Comparator. No human mathematical review is claimed.


\begin{thebibliography}{10}
\bibitem{BH} A. Beurling and H. Helson, Fourier--Stieltjes transforms with bounded powers, \emph{Math. Scand.} 1 (1953), 120--126.
\bibitem{Leb12} V. V. Lebedev, Absolutely convergent Fourier series. An improvement of the Beurling--Helson theorem, \emph{Funct. Anal. Appl.} 46 (2012), 121--132, \href{https://arxiv.org/abs/1112.4892v3}{arXiv:1112.4892v3}, Remark~5.
\bibitem{KS} S. V. Konyagin and I. D. Shkredov, A quantitative version of the Beurling--Helson theorem, \emph{Funct. Anal. Appl.} 49 (2015), \href{https://arxiv.org/abs/1401.4429}{arXiv:1401.4429}.
\bibitem{Sanders} T. Sanders, On the bounds in Lebedev's quantitative Beurling--Helson Theorem, \emph{Journal of Fourier Analysis and Applications}, accepted 8 December 2026, \href{https://ora.ox.ac.uk/objects/uuid:19dc1d02-80fd-486c-a381-14479f6742fe}{Oxford Research Archive bibliographic record (Pubs ID 2504484; acceptance date 8 December 2026)}. April preprint titled \emph{The quantitative Beurling--Helson Theorem}, \href{https://arxiv.org/abs/2604.07324v1}{arXiv:2604.07324v1}, Theorem~1.4.
\bibitem{Ohrysko} P. Ohrysko, A proof of Kahane's conjecture in the Wiener algebra, preprint \href{https://arxiv.org/abs/2610.14981v1}{\mbox{arXiv:2610.14981v1}} (2026), Section~8.2.
\bibitem{vanKampen} E. R. van Kampen, On almost periodic functions of constant absolute value, \emph{J. London Math. Soc.} 12 (1937), 3--6.
\bibitem{Gorin} E. A. Gorin, A function-algebra variant of a theorem of Bohr--van Kampen, \emph{Math. USSR-Sb.} 11 (1970), 233--243.
\bibitem{Taylor} J. L. Taylor, Inverses, logarithms, and idempotents in \(M(G)\), \emph{Rocky Mountain J. Math.} 2 (1972), 183--206, \href{https://doi.org/10.1216/RMJ-1972-2-2-183}{doi:10.1216/RMJ-1972-2-2-183}.
\bibitem{Corwin} L. J. Corwin, Unitary measures on LCA groups, \emph{Trans. Amer. Math. Soc.} 196 (1974), 425--430, \href{https://doi.org/10.1090/S0002-9947-1974-0358219-3}{doi:10.1090/S0002-9947-1974-0358219-3}.
\bibitem{FK} A. Frieze and R. Kannan, Quick approximation to matrices and applications, \emph{Combinatorica} 19 (1999), 175--220, \href{https://doi.org/10.1007/s004930050052}{doi:10.1007/s004930050052}.
\end{thebibliography}
\end{document}